\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,enumitem}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Line energy fluctuations and the thermal window of the critical four-state random-cluster model},
pdfauthor={Yan Ru Pei},
pdfkeywords={random-cluster model, four-state Potts model, central limit theorem, line defect, near-critical percolation}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\cC}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\rad}[1]{\lVert #1\rVert_\infty}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\title{\bfseries Line energy fluctuations and the thermal window\\of the critical four-state random-cluster model}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25765875}{\nolinkurl{https://doi.org/10.5281/zenodo.25765875}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
We count open bonds along a horizontal segment of length \(m\) in the critical four-state random-cluster model on the square lattice. The variance per bond is slowly varying. After centering and division by the standard deviation the count converges to a standard Gaussian, with convergence of all real exponential moments. The same limit holds uniformly over prescribed Potts colors on the perimeter of a rectangle, with the plane centering and normalization. We also give a criterion for a bulk perturbation of order \(n^{-3/2}\) to lie in the thermal window. Divide the centered line pressure by the square of the defect strength. The perturbation lies in the window precisely when the difference of these normalized pressures at two strengths in a sufficiently large fixed ratio stays bounded as both strengths tend to zero. The proof compares conditional variances across spin boundaries and finds a positive variance increment from circuits around the segment. We use no logarithmic asymptotic for the mixing rate.
\end{abstract}

\section{Two measurements on a line}

How much does a single row of bonds tell us about the response of a square to a change of temperature? We study two measurements in the critical plane. The first is the fluctuation of the number of open bonds in a long segment. The second is the cost per unit length of changing the bond weights along the row. They have the same leading coefficient at corresponding scales, up to a factor of two. To test the thermal window we will need to resolve a smaller term.

Let \(\phi_p\) be the plane random-cluster law on the nearest-neighbor square lattice with cluster weight \(4\), and write \(\phi=\phi_{\pc}\) at \(\pc=2/3\). Write \(\omega_e\) for the indicator that bond \(e\) is open. For \(e_i=\{(i,0),(i+1,0)\}\) put
\[
 X_m=\sum_{i=0}^{m-1}(\omega_{e_i}-\phi[\omega_{e_i}]),\qquad
 W_m=\Var_\phi X_m,\qquad v_m=W_m/m .
\]
All lengths on the row count bonds. Write \(\Lambda_m=[-m,m]^2\cap\Z^2\), with all edges between its vertices, and let \(\phi_m^1,\phi_m^0\) denote the critical laws there with wired and free boundary conditions. The response of one bond and the two scales we will use are
\[
 d(m)=\phi_m^1[\omega_{e_0}]-\phi_m^0[\omega_{e_0}],\qquad
 B_m=m d(m),\qquad A_m=B_m^2/m=m d(m)^2.
\]
The quantity \(B_m\) controls how far a boundary condition can move the mean on the segment.

\begin{theorem}[Line fluctuations]\label{thm:clt}
As \(m\to\infty\), \(A_m=o(v_m)\) and \(v_m\) is slowly varying, that is,
\(v_{\lfloor cm\rfloor}/v_m\to1\) for every fixed \(c>0\). Moreover
\[
 \frac{X_m}{\sqrt{W_m}}\ \Longrightarrow\ \mathcal N(0,1),
 \qquad
 \E\exp\left(s\frac{X_m}{\sqrt{W_m}}\right)\ \longrightarrow\ e^{s^2/2}
 \quad(s\in\R).
\]
Both limits hold in the plane and uniformly over all prescribed perimeter colors of the critical four-state Potts model on \([0,m]\times[-m,m]\) with Edwards--Sokal bonds. In the latter case we keep the plane mean in \(X_m\) and the plane variance \(W_m\).
\end{theorem}

In the rectangle the spin weight is \(3\) per equal-color edge and \(1\) per unequal-color edge. Given the spins, open equal-color edges independently with probability \(2/3\) and close the others \cite{ES}. The two ends of the segment are on the prescribed perimeter.

For \(t\in\R\) define the centered line pressure and its quadratic normalization by
\[
 f(t)=\lim_{m\to\infty}\frac1m\log\phi[e^{tX_m}],\qquad
 G(t)=\frac{f(t)}{t^2}\quad(t\ne0).
\]
The tilt adds \(t\) to the log odds of each bond in the segment. Positive association of the two exponentials on adjacent segments, both increasing or both decreasing, gives superadditivity of the log moment. Since \(|X_m|\le m\), the limit exists and equals the supremum over \(m\). We take this limit before sending \(t\) to zero. Ott and Velenik \cite[Theorems~1.1--1.4]{OV} study the geometry of a line of modified couplings for longitudinal correlations above the transition and interface pinning below it. Here the ambient system stays at criticality.

\begin{theorem}[Line pressure]\label{thm:pressure}
There are \(\varepsilon>0\) and \(R_0>1\) such that for every fixed \(R\ge R_0\), all sufficiently large dyadic \(m\), and either sign of \(t\),
\begin{equation}\label{eq:pressure}
 c_R A_m\le G(t/R)-G(t)\le C_R A_m
 \qquad\text{if}\qquad \varepsilon/2\le |t|B_m\le\varepsilon ,
\end{equation}
where \(0<c_R\le C_R<\infty\). In this range \(G(t)=v_m/2+O(A_m)\).
\end{theorem}

Thus \(G(t)\sim v_m/2\) by Theorem~\ref{thm:clt}. The difference in \eqref{eq:pressure} measures the contribution of a fixed range of scales to the normalized pressure.

Let \(\cC_r\) denote an open left-to-right crossing of \(\Lambda_r\) using its own bonds, without boundary identifications. Following Duminil-Copin and Manolescu \cite[Definition~1.2]{DM}, fix \(\delta>0\) sufficiently small and put
\[
 L(p)=\inf\{r\in\Z_{\ge1}:\phi_p(\cC_r)\notin[\delta,1-\delta]\},
 \qquad \inf\varnothing=\infty.
\]
This characteristic length is infinite at \(\pc\). We say the perturbation lies in the thermal window on squares of side \(n\) if \(n/L(p_n)\) stays bounded.

\begin{corollary}[A criterion at power \(3/2\)]\label{cor:window}
Fix \(\lambda\ne0\) and put \(p_n=1-\exp(-\log3-\lambda n^{-3/2})\) for all sufficiently large \(n\). For \(R\) as in Theorem~\ref{thm:pressure},
\begin{align*}
 n/L(p_n)=O(1)&\quad\Longleftrightarrow\quad
 G(t/R)-G(t)=O(1)\quad(t\downarrow0),\\
 n/L(p_n)\longrightarrow0&\quad\Longleftrightarrow\quad
 G(t/R)-G(t)\longrightarrow0\quad(t\downarrow0).
\end{align*}
In either test it suffices to take \(t=2^{-j}\), \(j\to\infty\). One can also use negative \(t\) throughout.
\end{corollary}

For the free square \(\{0,\ldots,n\}^2\), boundedness gives mutual absolute continuity of common subsequential weak limits under the same observation map into a fixed separable metric space \cite[Corollary~1.2]{Height}. Vanishing gives convergence in total variation between the two laws on the entire square \cite[Theorems~1.1 and~1.5]{NC}. These implications compare \(p_n\) with \(\pc\).

\paragraph{Relation to the logarithmic correction.}
Wu and Peng \cite[Theorem~1 and Section~9.1]{WP} report the stronger estimate
\(d(m)\asymp m^{-1/2}(\log m)^{-3/4}\) for the same bond response. If one takes that estimate as given, \(A_m\asymp(\log m)^{-3/2}\), their length estimate gives \(n/L(p_n)\asymp(\log n)^{-1/2}\), and \eqref{eq:pressure} gives a pressure difference of order \((\log m)^{-3/2}\) in its stated range. The row covariances would be summable, since at separation \(j\ge2\) they are bounded by \(C d(j)^2\) by \cite[Lemma~5.3, (5.3) and Remark~5.8]{DM}. The bounded stationary sequence on the row is associated and has positive marginal variance. Thus the plane limit in distribution would follow from the central limit theorem for associated variables of Newman \cite{Newman}, in the form of Cox and Grimmett \cite[Theorem~1.2]{CG}. We do not use the logarithmic estimate. Our argument gives exponential moments and uniformity in the prescribed colors and does not decide the finiteness of the limiting variance per bond or the size of the pressure difference independently of \(A_m\).

\paragraph{Why subtract two pressures?}
The scaling relation of Duminil-Copin and Manolescu reduces the bulk question to the size of \(A_m\). As Wu and Peng also point out \cite[Section~1]{WP}, even exact limiting ratios of \(d\) at fixed dilations can miss a logarithmic correction. The functions \(s^{-1/2}(1+\log s)^b\) have the same limiting ratios for all real \(b\), while \(s\) times their square may vanish, stay constant or diverge. The leading pressure averages the contributions of many scales, which can obscure the same distinction.

We cut the segment into intervals by exposing Potts spins on vertical walls. For a dyadic interval of length \(m\), changing its perimeter colors changes the variance by \(O(B_m^2)\). Subtracting the full quadratic term then leaves an error \(O(|t|^3B_m^3)\) in the log moment. These estimates locate \(G(t)\) within \(O(A_m)\) of \(v_m/2\) in the range of \eqref{eq:pressure}. To see an increment larger than this error we return to the bond law. A primal circuit and a dual circuit give two different conditional means, forcing \(v_m-v_{m/k}\ge c A_m\) for a fixed large dyadic \(k\). Adding these gains forwards proves the pressure estimate. Adding them backwards shows that the boundary shift is negligible on the scale of the standard deviation.

\section{Boundary influence at criticality}\label{sec:inputs}

On a finite graph with boundary partition \(\xi\), the FK weight of an open set \(\omega\) is proportional to
\[
 (p/(1-p))^{|\omega|}4^{k_\xi(\omega)},
\]
where \(k_\xi\) counts components, including isolated vertices, after identification within the blocks of \(\xi\). Free conditions leave the perimeter separate and wired conditions identify it all. We use the spatial Markov property, positive association (FKG), boundary comparison and uniqueness of the plane law as in \cite[Sections~1--2]{DM}. Conditioning down to a smaller square shows that \(d\) is nonincreasing. It is positive. Indeed, expose the other edges successively in an ordered free and wired coupling with common uniforms. With positive probability both samples have only the two straight open paths along the row from the endpoints of \(e_0\) out to opposite sides. On this common pattern the conditional opening probabilities at \(e_0\) are \(1/3\) and \(2/3\).

For \(1\le r<N\) set \(D(r,N)=\phi_N^1(\cC_r)-\phi_N^0(\cC_r)\), and use \(D(r,r)=1\) by convention. We write \(u\asymp v\) when their ratio is bounded above and below by positive constants uniform in the varying scales. The mixing and arm estimates of Duminil-Copin and Manolescu give
\begin{equation}\label{eq:dm}
 d(r)D(r,N)\asymp d(N),\qquad D(r,N)\ge c(r/N)^{2-b},
 \qquad \pi_4(r,N)\le C(r/N)^\alpha D(r,N)
\end{equation}
for some \(b,\alpha>0\). Here \(\pi_4\) is the plane probability of four disjoint arms across the square annulus, alternating between open primal and open dual paths. A dual edge is open when its primal edge is closed. We use arms above a fixed minimum inner radius. In the journal version of \cite{DM}, use Theorem~1.6(ii) at \(1,r,N\) and Lemma~4.11 for \(D(1,N)\asymp d(N)\), Proposition~1.8 for the second bound and Theorem~1.6(iv) with Proposition~2.3 for the third. Changing a radius by a bounded factor costs a constant in the comparisons for \(d,D\).

We use two more consequences of \cite{DM}. For an event \(U\) on the edges of \(\Lambda_r\) and \(V\) on edges with both ends outside \(\Lambda_{2r}\),
\begin{equation}\label{eq:relative}
 \phi(U\cap V)\le C\phi(U)\phi(V)
\end{equation}
by Theorem~1.6(v). The rectangle crossing estimates of Theorem~2.1 apply with any boundary partition if the rectangle has a buffer of fixed relative width. Four overlapping strips and FKG thus give a positive lower bound for a surrounding circuit of either specified color in an annulus of fixed aspect ratio. For dual crossings use the upper bound on transverse primal crossings. We keep the strips away from both rims, so the bound holds also conditional on all edges outside the annulus.

\subsection{Two uses of a fixed ratio}

For each sufficiently small fixed \(\eta>0\),
\begin{equation}\label{eq:lower}
 \liminf_{N\to\infty}D(\lfloor\eta N\rfloor,N)\ge c\sqrt\eta
\end{equation}
by the six-vertex height estimate \cite[Theorem~1.1]{Height}. For the fluctuation theorem we will also use
\begin{equation}\label{eq:upper}
 \limsup_{N\to\infty}D(\lfloor\eta N\rfloor,N)\le C\sqrt\eta .
\end{equation}
The constants are independent of \(\eta\). The scale beyond which the bounds hold with relaxed constants may depend on \(\eta\).

Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia \cite[p.~19, proof of (1.9)]{Chen} display both bounds for a crossing of \([0,r]^2\). Their difference in (2.1) is comparable to ours for \(2r<N\) by \cite[Lemma~4.11, (4.13)]{DM}. Liu, Wu and Zhuang \cite[p.~5, proof of Theorem~1.8]{LWZ} give the estimate under their loop convergence conjecture, with exponent \(3\kappa/8-1\), equal to \(1/2\) at four. Appendix~\ref{sec:upper} gives a separate proof of \eqref{eq:upper} using the free-square case of the loop convergence theorem of Avérous et al.\ \cite{ADHLM}. We specify there the precise preprint input we take as given. The pressure theorem and its corollary require only \eqref{eq:lower} of these two bounds.

Taking \(N=2^j m\) in \eqref{eq:lower} and using \eqref{eq:dm} gives
\begin{equation}\label{eq:forward}
 \liminf_{m\to\infty}\frac{d(2^jm)}{d(m)}\ge c\,2^{-j/2}
 \qquad(j\ge1).
\end{equation}
The constant works for every fixed \(j\), by \eqref{eq:dm} also for the finitely many small \(j\). The upper bound gives the corresponding limsup with \(C\) in place of \(c\).

For comparisons across arbitrarily many scales we use the iteration of \cite[Lemma~3.1]{NC}. Given \(1/2<\gamma<1\), choose one dyadic \(M\) large enough that \eqref{eq:forward} implies \(d(Mr)\ge M^{-\gamma}d(r)\) beyond a fixed \(r_0\). Iterating and using monotonicity between successive powers, then absorbing \(r<r_0\) by positivity, gives
\begin{equation}\label{eq:coarse}
 d(r)\le C_\gamma(m/r)^\gamma d(m),\qquad
 B_r\le C_\gamma(r/m)^{1-\gamma}B_m\quad(1\le r\le m).
\end{equation}
In particular \(\sum_{r=1}^m d(r)\le C_\gamma B_m\), \(B_m\to\infty\) and \(B_{2m}\le2B_m\), the last by monotonicity of \(d\).

\subsection{Prescribing the Potts perimeter}

Write \(\E^\tau\) for the critical joint law with prescribed perimeter spins \(\tau\), using subscripts for the domain when needed. We extend \(\phi\) to spins by coloring plane clusters independently and uniformly. This gives the Edwards--Sokal specification by free exhaustion. Indeed, dual circuits in disjoint buffered annuli at successive factors of four prevent a cluster from any fixed set reaching infinity, with the probability of missing all the circuits decaying geometrically in their number. Thus the partitions on a fixed set converge, and the local conditional identities pass to the limit against cylinder events. The spin specification uses only perimeter spins and the bond trials use only endpoint colors.

\begin{lemma}\label{lem:color}
For every perimeter coloring of \(\Lambda_L\),
\begin{align}
 |\E^\tau\omega_{e_0}-\phi[\omega_{e_0}]|&\le C d(L),\label{eq:color}\\
 \TV(\mathcal L^\tau(\sigma|_{\Lambda_r}),\mathcal L_\phi(\sigma|_{\Lambda_r}))
 &\le C(r/L)^a \qquad(1\le r\le L)\label{eq:tv}
\end{align}
for some \(a\in(0,1)\), where \(\sigma\) denotes the spin configuration.
\end{lemma}

\begin{proof}
We adapt the three-state bond argument of \cite[Proposition~4.1]{Potts}. Write \(P=\phi_L^1\) and let \(H\) prohibit an open path inside the square between perimeter vertices of different colors. These paths use physical edges only. The required bond law is \(P(\cdot\mid H)\). Each compatible component meeting the perimeter has a single possible color, while each other component has four. The factor four for the wired component in \(P\) is constant.

\paragraph{A rare conditioning event.}
Let \(H_j\) check the same prohibition after deleting all edges of \(\Lambda_j\), with \(H_0=H\). For \(j\le L/2\),
\[
 P(H)\le P(H_j)\le C P(H).
\]
A dual circuit in the annulus from \(5L/8\) to \(7L/8\) prevents a path from the perimeter using the deleted edges. Its probability given \(H_j\) is bounded below, since both events are decreasing. For \(0\le j<k\le L/128\) we claim
\begin{equation}\label{eq:forbid}
 P(H_k\setminus H_j)\le C P(H)(k/L)^\alpha D(k,L).
\end{equation}

Follow a forbidden path witnessing failure of \(H_j\) from each end up to its first use of an edge of \(\Lambda_k\). In the graph omitting those edges the two pieces lie in distinct physical open components by \(H_k\). In the annulus from \(2k\) to \(L/8\) take simple crossings from the last inner exit to the next outer hit. They cut this same annulus into two quadrilaterals. Neither quadrilateral admits an open path joining the cuts. In each, the boundary of the vertices reachable from the first cut gives a dual-open path between the two rims. One may cut on half-grid walls with the vertices of each primal cut as lateral sides. The two dual crossings lie in opposite gaps and cannot cross either primal cut. Trimming a bounded number of layers, and enlarging the inner scale to a fixed minimum if needed, gives four disjoint alternating arms. In the trimmed annulus keep each arm from its last inner hit before its first outer hit. Their order follows from the disjoint original crossings.

Keep also the exterior event \(H_{\lfloor L/2\rfloor}\). To apply \eqref{eq:relative}, realize \(P\) by conditioning the plane on an event \(J\) opening every outward edge from the perimeter and the circuit along the next square. This leaves all induced edges unspecified. The arms use edges within radius \(L/8+O(1)\), and \(J\cap H_{\lfloor L/2\rfloor}\) uses edges with both ends outside radius \(L/2-2\). Apply \eqref{eq:relative}, divide by \(\phi(J)\), then apply the preceding probability comparison and \eqref{eq:dm}. This proves \eqref{eq:forbid}, with bounded ratios covered by the second bound in \eqref{eq:dm}.

Put \(Y=\omega_{e_0}-\phi[\omega_{e_0}]\). Take successive \(j,k\) in \(0,1,2,4,\ldots,u\), ending at the largest dyadic \(u\le L/128\). The event \(H_k\setminus H_j\) is measurable off the induced edges of \(\Lambda_j\). Hence
\[
 |P[Y\ind_{H_k\setminus H_j}]|\le d(j)P(H_k\setminus H_j)
\]
by boundary comparison, using \(1\) in place of \(d(0)\). Likewise \(|P[Y\ind_{H_u}]|\le d(u)P(H_u)\). Subtract the increments from this last expectation and divide by \(P(H)\). By \eqref{eq:dm} and \eqref{eq:forbid} the bound is
\[
 C d(u)+C d(L)\sum_{k=1,2,4,\ldots,u}(k/L)^\alpha\le C' d(L).
\]
Bounded \(L\) costs a constant since \(d(L)>0\). This proves \eqref{eq:color}.

\paragraph{Coupling the spins.}
Couple the conditioned law and the plane restriction below a common wired sample. Starting at its perimeter, explore all physical clusters of the wired sample meeting the perimeter, testing each edge incident to a reached vertex. Reveal this same edge in all three samples with one uniform variable. The plane sample may start by drawing its exterior partition. Under ordered histories every identification in a lower sample is also present in the upper sample. For the prescribed colors the remaining restriction \(H\) is decreasing, so FKG for the law before imposing it can only lower the opening probability upon conditioning. These comparisons justify the exploration at each adaptive step.

All edges leaving the reached set are closed in all samples. On the remaining subgraph all three laws are free FK, since the color restriction imposes no further condition. Complete the configurations identically there and use common independent uniform colors on their clusters. The spins agree in \(\Lambda_r\) unless the upper exploration reaches it. Disjoint buffered annuli at factors of four between \(r\) and \(L\) each admit a blocking dual circuit with conditional probability bounded below given everything off the annulus. Successive conditioning proves \eqref{eq:tv}, decreasing \(a\) if necessary.
\end{proof}

\section{Cutting the row at spin boundaries}

For an interval \(I=[i,i+b]\) on the row let \(C_I=I\times[-b,b]\) and let \(X_I\) be the corresponding sum with the plane centering. For perimeter spins \(\tau\) of \(C_I\) put
\[
 \mu_I(\tau)=\E^\tau X_I,\qquad W_I(\tau)=\Var^\tau X_I .
\]
The plane variance is denoted by \(W_b\) without an argument. Fix henceforth
\[
 \frac12<\gamma<\min\{2/3,(1+a)/2\}
\]
in \eqref{eq:coarse}. The two strict upper bounds will allow summation of the cubic and quadratic errors respectively.

\begin{proposition}\label{prop:variance}
For dyadic \(b\) and every \(\tau\),
\begin{equation}\label{eq:variance}
 |\mu_I(\tau)|\le C B_b,\qquad |W_I(\tau)-W_b|\le C B_b^2 .
\end{equation}
\end{proposition}

\begin{proof}
At each left endpoint of a tested edge, inscribe a square of radius equal to the depth of that site in \(C_I\) and condition on its perimeter spins. Summing \eqref{eq:color} over the available depths and using a constant at the ends costs at most \(C(1+\sum_{r\le b}d(r))\le C'B_b\).

To compare variances, bisect \(I\) into \(I_1,I_2\). Reveal the spins outside the open interiors of the two smaller rectangles, including their common vertical wall. Given these spins, the two interiors are independent by the nearest-neighbor specification. The two lists of bond trials are disjoint and independent given the spins, even for trials with both endpoints already exposed. Thus the two sums are conditionally independent with the prescribed perimeter laws of the two children.

For \(b\ge2\) put
\[
 V_I(\tau)=\Var^\tau\big(\mu_{I_1}(\tau_1)+\mu_{I_2}(\tau_2)\big)
\]
where \(\tau_i\) are the random child perimeters. At length one set \(V_I=W_I\). In either case \(0\le V_I\le C B_b^2\) by the mean estimate and \(d(1)>0\). Iterating total variance over the tree of bisections gives
\[
 W_I(\tau)=\sum_{J}\E^\tau V_J(\tau_J),\qquad
 W_b=\Var_\phi\mu_I(\tau_I)+\sum_{J}\E_\phi V_J(\tau_J).
\]
Both sums include \(I\) and all its descendants. In particular the local function \(V_J\) is the same under both expectations.

A descendant \(J\) of length \(u\) at distance \(s\) from the nearer vertical side of \(C_I\) contributes at most
\[
 C B_u^2(1+s/u)^{-a}
\]
to the absolute difference of the sums. For \(s\le4u\) use the deterministic bound. Otherwise the square of radius \(\lfloor s/2\rfloor\) about a middle vertex of \(J\) lies in the parent, and the concentric square of radius \(u\) contains \(C_J\). Condition on the larger perimeter and use \eqref{eq:tv}. Summing from the two ends costs at most \(C B_u^2(b/u)^{1-a}\) at length \(u\). By \eqref{eq:coarse} the sum over all dyadic \(u\le b\) is at most
\[
 C B_b^2\sum_{u\le b,\ u\ \mathrm{dyadic}} (u/b)^{1+a-2\gamma}\le C'B_b^2 .
\]
The additional root variance has the same bound by the mean estimate.
\end{proof}

\begin{proposition}\label{prop:cubic}
There is \(\lambda_0>0\) such that for dyadic \(b\) and real \(t\) with \(|t|B_b\le\lambda_0\), uniformly over \(\tau\),
\begin{align}
 \log\E^\tau e^{tX_I}&=t\mu_I(\tau)+\tfrac12 t^2 W_I(\tau)+O(|t|^3 B_b^3),\label{eq:cubic}\\
 \log\phi[e^{tX_b}]&=\tfrac12t^2 W_b+O(|t|^3B_b^3).\label{eq:plane}
\end{align}
\end{proposition}

\begin{proof}
Keep the entire conditional variance in the quadratic term. This permits the large deterministic part \(W_b\) to cancel before we expand the exponential. Fix the root and \(t\) as in the statement. On every descendant of length \(u\), \(|t| B_u\le C_\gamma\lambda_0\) by \eqref{eq:coarse}.

Write \(r_J\) for the supremum over colors of the absolute remainder in \eqref{eq:cubic} at a node \(J\) of length \(u\). At a leaf it is at most \(C|t|^3 B_1^3\) by boundedness. At a parent condition as before, multiply the two child moments, then discard their log remainders. Positivity bounds the resulting change in the parent logarithm by \(r_{J_1}+r_{J_2}\) with coefficient one. Factor out the exponential of \(t\mu_J+t^2 W_{u/2}\). The remaining term is
\[
 \log\E^\tau\exp(tU+t^2 Z/2),\qquad
 \begin{aligned}
 U&=\mu_{J_1}+\mu_{J_2}-\mu_J,\\
 Z&=W_{J_1}+W_{J_2}-2 W_{u/2},
 \end{aligned}
\]
where all functions of perimeter colors are evaluated at the corresponding spins. We have \(\E^\tau U=0\), \(|U|\le C B_u\) and \(|Z|\le C B_u^2\) by \eqref{eq:variance}. For \(\lambda_0\) small, Taylor expansion of the exponential and then the logarithm gives
\[
 \tfrac12t^2\E^\tau[Z+U^2]+O(|t|^3 B_u^3).
\]
The mixed quadratic term costs third order and the log correction costs fourth order. Restoring the deterministic term gives exactly \(t^2 W_J/2\) at second order by total variance. Thus the sum of the errors at the root is bounded by
\[
 C |t|^3\sum_{u\le b,\ u\ \mathrm{dyadic}}\frac bu B_u^3
 \le C' |t|^3 B_b^3\sum_{u\le b,\ u\ \mathrm{dyadic}}(u/b)^{2-3\gamma}
 \le C'' |t|^3 B_b^3.
\]
Finally condition the plane on the root perimeter and repeat this expansion with \(U=\mu_I\), \(Z=W_I-W_b\). Both \(\E_\phi U\) and \(\E_\phi[Z+U^2]\) vanish. This proves \eqref{eq:plane}.
\end{proof}

\section{Variance gained over a fixed range of scales}

\begin{proposition}\label{prop:gain}
The sequence \(v_m\) is nondecreasing. There is a fixed dyadic integer \(k>1\) such that for every sufficiently large dyadic \(m\),
\begin{equation}\label{eq:increments}
 v_{2m}-v_m\le C A_m,\qquad v_m-v_{m/k}\ge c A_m.
\end{equation}
\end{proposition}

\begin{proof}
Stationarity gives
\[
 v_m=\Var_\phi\omega_{e_0}
 +2\sum_{1\le j<m}(1-j/m)\Cov_\phi(\omega_{e_0},\omega_{e_j}).
\]
The covariances are nonnegative by FKG. For two adjacent intervals of length \(m\) in the plane, condition on the spins off the two open rectangle interiors. If \(\mu_1,\mu_2\) are the resulting means, conditional independence gives
\[
 W_{2m}-2W_m=2\Cov_\phi(\mu_1,\mu_2)\le C B_m^2
\]
by \eqref{eq:variance}. This proves the upper bound.

For the opposite direction reveal bonds instead of spins. Let \(z=(\lfloor m/2\rfloor,0)\) and let \(\mathcal F\) be generated by all bonds except the induced edges of \(z+\Lambda_{2m}\). We claim
\begin{equation}\label{eq:outside}
 \Var_\phi\big(\E_\phi[X_m\mid\mathcal F]\big)\ge c_0 B_m^2.
\end{equation}
Use two events in \(\mathcal F\), a surrounding open primal circuit and a surrounding open dual circuit in the annulus of radii \(3m,4m\) at \(z\). Each has probability bounded below. On each event choose the outermost circuit of that type. This choice is determined from outside, as in \cite[(2.5)--(2.6)]{LWZ}. Indeed two surrounding circuits have an enclosing outer envelope on their union, obtained by splicing exterior excursions and filling holes. A larger envelope can be detected using just the circuit and its exterior. The same argument works on the shifted dual lattice.

The primal circuit wires the interior, whereas the closed bonds crossed by the dual circuit leave the interior free. For every \(e_i\) on the segment both interiors lie in \((i,0)+\Lambda_{8m}\). By domain comparison, the expectation of \(\omega_{e_i}\) on the primal event is at least its wired expectation in that larger square, and on the dual event at most its free expectation there. Thus the two conditional means of \(X_m\) differ by at least \(m d(8m)\ge c B_m\). One has absolute value at least half that large. Conditional Jensen proves \eqref{eq:outside}, even if the events overlap.

Divide the segment into \(k\) equal intervals with centered sums \(X^{(i)}\). Every left endpoint has a radius-\(m\) square inside the unexposed square. Comparing within these squares gives \(|\E_\phi[X^{(i)}\mid\mathcal F]|\le B_m/k\). Given \(\mathcal F\), the remaining FK law with its induced partition has FKG. Summing the ordered off-diagonal terms in total covariance therefore gives
\begin{align*}
 m(v_m-v_{m/k})
 &=\sum_{i\ne j}\Cov_\phi(X^{(i)},X^{(j)})\\
 &\ge\Var_\phi\big(\E_\phi[X_m\mid\mathcal F]\big)
       -\sum_i\Var_\phi\big(\E_\phi[X^{(i)}\mid\mathcal F]\big)\\
 &\ge (c_0-1/k)B_m^2 .
\end{align*}
Fix \(k\) dyadic with \(1/k<c_0/2\).
\end{proof}

For each fixed integer \(J\ge1\), \eqref{eq:forward} gives \(A_{k^jm}\ge c A_m\) for all \(1\le j\le J\) once \(m\) is sufficiently large depending on \(J\). The same \(c\) works for all \(J\). Adding the lower increments at these scales gives
\begin{equation}\label{eq:sum}
 v_{k^Jm}-v_m\ge c_1 J A_m.
\end{equation}
This distinction between a common constant and a common starting scale is essential.

\section{The pressure difference and the thermal window}

\begin{proof}[Proof of Theorem~\ref{thm:pressure}]
Put \(x=|t|B_m\) for dyadic \(m\). We first show for \(0<x\le\lambda_0\) that
\begin{equation}\label{eq:squeeze}
 v_m/2-C x A_m\le G(t)\le v_m/2+C(x^{-1}+1+x)A_m .
\end{equation}
The lower bound follows by testing the supremum for \(f\) at \(m\) and using \eqref{eq:plane}. For the upper bound split a long multiple of \(m\) into adjacent intervals of length \(m\). Condition on the spins outside all open rectangle interiors and multiply the conditional moments. Each factor has logarithm at most
\[
 C x+t^2 W_m/2+C x^2+C x^3
\]
by \eqref{eq:variance} and \eqref{eq:cubic}. Divide the sum by the full length times \(t^2\) and let the number of intervals tend to infinity. Since \(B_m^2/m=A_m\), this proves \eqref{eq:squeeze}.

Fix \(0<\varepsilon\le\lambda_0\). For \(\varepsilon/2\le x\le\varepsilon\), write \(C_0\) for the resulting bound on \(|G(t)-v_m/2|/A_m\). Choose \(J\) with \(c_1J/2>C_0+2\), then put \(K=k^J\). For \(R\ge K\), monotonicity of \(d\) gives \(|t/R|B_{Km}\le\varepsilon K/R\) and \(A_{Km}\le K A_m\). Apply the lower bound of \eqref{eq:squeeze} at \(Km\) and use \eqref{eq:sum} to obtain
\[
 G(t/R)-G(t)\ge (c_1J/2-C_0-C\varepsilon K^2/R)A_m .
\]
Choose \(R_0\ge K\) large enough that the last cost is at most one for \(R\ge R_0\). For the upper bound use \eqref{eq:squeeze} at the same length \(m\) for both \(t\) and \(t/R\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:window}]
For every sufficiently small \(|t|>0\) take the first dyadic \(m\) for which \(|t|B_m\ge\varepsilon/2\). This exists since \(B_m\to\infty\), and \(B_{2m}\le2B_m\) puts it in the required range. It tends to infinity as \(t\to0\). Conversely for every large dyadic \(m\) the interval \([\varepsilon/(2B_m),\varepsilon/B_m]\) contains a dyadic strength. Thus boundedness or vanishing of the difference, even on the specified discrete test, is equivalent to the corresponding property of \(A_m\) on dyadic scales. Comparison \eqref{eq:dm} covers all intervening integers.

Write \(g(n)=n^2d(n)\). The scaling relation of \cite[Theorems~1.3 and~1.11, (1.27)]{DM} gives \(|p-\pc|g(L(p))\asymp1\) near \(\pc\) on either side. For the integer-valued length one can use the threshold argument of \cite[Remark~2.1]{NC}. In detail, write \(p(s)=\pc+\operatorname{sgn}(p-\pc)s\), \(t_0=|p-\pc|\) and \(L=L(p)\). The absolute change \(H(s)\) from criticality in the crossing probability of \(\Lambda_L\) is continuous by uniqueness and boundary approximation. We have \(H(t_0)\ge c>0\) by choice of \(\delta\). For \(0<s<t_0\), \(L(p(s))\ge L\) and by \cite[Corollary~7.1(i), Theorem~1.6(iii)]{DM}, \(H'(s)\ge c' g(L)\). When \(L(p(s))\le M L\) the same derivative is at most \(C_M g(L)\), since the sum in (7.1) then runs only up to \(ML\) and the single-edge response decreases with radius. At
\[
 s_0=\inf\{s\in(0,t_0]: L(p(s))\le M L\}
\]
we have \(H(s_0)\le C M^{-\nu}\) for some \(\nu>0\) by continuity and \cite[Theorem~1.4]{DM} below the threshold. Choose \(M\) fixed to make this less than \(c/2\). The mean value theorem on \([0,t_0]\) and \([s_0,t_0]\) gives the two bounds.

By \eqref{eq:coarse} and monotonicity,
\[
 c(m/b)^{2-\gamma}\le g(m)/g(b)\le(m/b)^2\qquad(m\ge b).
\]
Consequently \(n/L(p_n)\) is bounded or tends to zero exactly when \(g(n)/g(L(p_n))\) has the same property, by using these inequalities in either order. The latter ratio satisfies
\[
 \frac{g(n)}{g(L(p_n))}\asymp |p_n-\pc|g(n)\asymp \sqrt{A_n},
 \qquad p_n-\pc=(\lambda/3)n^{-3/2}+O_\lambda(n^{-3}).
\]
This proves the tests. The square consequences stated after the corollary use \eqref{eq:lower} as hypothesis (H4) of \cite{NC}. In particular, in the vanishing case the log odds shift \(h_n=\log(p_n/(1-p_n))-\log2\) satisfies \(|h_n|g(n)\to0\). The second moment of the density of the perturbed free square relative to the critical free square tends to one by \cite[Section~5.1]{NC}, giving the total variation assertion by Cauchy--Schwarz.
\end{proof}

\section{Fluctuations with the plane normalization}

\begin{proof}[Proof of Theorem~\ref{thm:clt}]
We now use the upper estimate \eqref{eq:upper}. By \eqref{eq:dm}, for each fixed \(J\) and all sufficiently large dyadic \(m\),
\[
 A_{m/k^j}\ge c A_m\qquad(0\le j<J),
\]
with \(c\) independent of \(J\). Indeed, apply the fixed-ratio limsup separately at \(k^{-j}\), using bounded-factor comparison for the finitely many ratios outside its range. Summing the lower bound of \eqref{eq:increments} backwards gives \(v_m\ge c'J A_m\). Since \(J\) is arbitrary this proves \(A_m=o(v_m)\) on dyadic lengths. It extends to all integers by monotonicity of \(v_m\) and bounded-factor comparison of \(d\). The upper increment in \eqref{eq:increments} gives \(v_{2m}/v_m\to1\) on dyadic lengths. Bracketing both \(m\) and any fixed dilation between powers of two proves slow variation.

For fixed \(s\in\R\) put \(t=s/\sqrt{W_m}\). Then
\[
 |t|B_m=|s|\sqrt{A_m/v_m}\longrightarrow0.
\]
For dyadic \(m\), Propositions~\ref{prop:variance} and~\ref{prop:cubic} give the log moment \(s^2/2+o(1)\) uniformly in the plane and under the prescribed colors.

For arbitrary \(m\), partition the segment into intervals of the distinct dyadic lengths \(b\) in its binary expansion. For \(j=1,2,3\),
\(\sum_b B_b^j\le C B_m^j\) by \eqref{eq:coarse}. Conditional on the spins off the corresponding open rectangle interiors, the sums are independent. In the plane, total variance and \eqref{eq:variance} give
\[
 \left|W_m-\sum_b W_b\right|
 \le C\sum_b B_b^2+C\left(\sum_b B_b\right)^2\le C' B_m^2 .
\]
Under either law, each conditional log moment admits \eqref{eq:cubic} for large \(m\), since \(\max_b|t|B_b\to0\). Their sum differs from \(t^2 W_m/2\) by at most
\[
 C\big(|t|B_m+t^2 B_m^2+|t|^3 B_m^3\big)=o(1).
\]
Exponentiating these uniform upper and lower bounds removes the conditioning. This proves the claimed moment convergence. The moment generating function determines the normal limit along every sequence of perimeter assignments, which also gives the uniform weak convergence.
\end{proof}

\appendix
\section{The upper estimate at a fixed ratio}\label{sec:upper}

Here we prove \eqref{eq:upper}, writing \(t\) for the fixed geometric ratio \(\eta\) throughout this appendix. The lattice parameter remains critical with \(q=4\).
We adapt the circuit comparison for \(1<q<4\) in \cite[Section~2]{Mix}, following \cite[Section~2]{LWZ}. We show that wiring increases the probability of an open circuit enclosing a dual-open circuit by at least \(cD\). The event involves both colors. We first leave room between the outer circuit and the inner rim of a dyadic annulus. We pay for losing a circuit in this step only when the two exterior configurations induce different boundary conditions. Next we recover nesting parity from the free-square loop limit. Finally we pass an inequality for the two parity probabilities to \(\kappa=4\).

\subsection*{The loop input}
Let \(S=(-1,1)^2\). We use the following corrected square case of the unrefereed preprint of Avérous, Duminil-Copin, He, Lammers and Manolescu \cite[Theorem~1.2 and footnote~2]{ADHLM}. For free square grids of vanishing mesh with boundary curves converging uniformly to the boundary of \(S\) or a fixed dilation of it, the nested interfaces converge to nested \(\CLE_4\) there. More precisely, at each fixed positive diameter cutoff one can couple the collections so that, with probability tending to one, every loop above the cutoff on either side has a partner on the other within any prescribed positive error. Distance is uniform distance up to reparametrization and reversal. Several loops may have the same partner.

The boundary hypothesis matters. Under Carathéodory convergence alone a second disk of positive diameter can persist behind a narrowing channel and retain macroscopic loops. We use the Jordan-domain correction with uniform boundary convergence. Some details of this input are in unpublished proof notes of December 23--24, 2026. They concern the passage from correlations to the constant-boundary field law in the proof of \cite[Theorem~1.4, p.~50]{Field}, independence of the fields in separate components of a limiting loop, and the passage from the closed set to individual curves in \cite[Sections~2.3--2.4]{ADHLM}. In particular, two holes of one loop would share a sign, whereas distinct holes of the limiting carpet have conditionally independent fair signs \cite[(20.3)]{OAI}. One also needs to exclude backtracking along a limiting trace.

For the height estimates at \(c=2\) the corrections use \cite[results~1--4]{Reg} and the rotation argument of \cite[Section~16]{OAI} with \cite[Sections~2--9]{Angles}. These uses of \cite{OAI} are independent of the estimate in \cite[Section~9.3]{Earlier} disputed in \cite[Section~7.3]{Jardine}. We need no convergence of the whole-plane interfaces. The free-square statement above is the only lattice loop limit we take as input.

\subsection{A dyadic circuit with room on the inside}\label{sec:collar}

All references to \cite{DM} in this appendix use the numbering in \textup{arXiv:2011.15090v1}. We write \(\phi_N^\xi\) for the critical law on \(\Lambda_N\) with boundary partition \(\xi\), and \(\E_N^\xi\) for its expectation.

\begin{lemma}\label{lem:cut}
For \(4s<N\) there is an ordered coupling of the free and wired configurations outside the edges of \(\Lambda_s\) for which the induced partitions \(\zeta^-,\zeta^+\) on the cut satisfy
\[
 \PP(\zeta^-\ne\zeta^+)\le C D(s,N).
\]
Let \(E_r\) be the event \(A_r\) of \cite[p.~16]{DM}, an open primal circuit surrounding \(\Lambda_r\) in \(\operatorname{Ann}(r,2r)=\Lambda_{2r}\setminus\Lambda_{r-1}\). For \(8r<N\),
\[
 \phi_N^1(E_r)-\phi_N^0(E_r)\ge cD(2r,N).
\]
\end{lemma}

\begin{proof}
Mark the four corners of the outer square and take the top and bottom sides as primal petals. The resulting separated flower graph in \cite[Definition~3.1]{DM} omits the edges along those two sides. First couple the restrictions to these omitted edges in order under their actual full-square marginals. Given this pair of restrictions, use for each remaining graph the conditional law given its own restriction. On the free side the induced connections along the open pieces refine the partition wiring the two primal sides separately and leaving the interiors of the other sides free. On the wired side the partition dominates the one merging those two blocks. The corners belong to the primal sides. Thus every pair satisfies the extended boosting condition of \cite[Definition~3.5]{DM}.

Apply \cite[Theorem~4.1(i), Remark~4.2 and Theorem~4.8, (4.1), (4.13)]{DM} at scale \(s\). The coupling controls disagreement of the induced boundary partitions, including connections through the sampled sides. This gives the first estimate after averaging. Separately apply \cite[(4.14)]{DM} to the conditional pair at scale \(2r\), so the event there is exactly \(A_r\), and average again. Both estimates are uniform in the sampled states.
\end{proof}

For a curve \(\gamma\) write \(\ell(\gamma)=\min_{z\in\gamma}\rad z\) and \(h(\gamma)=\max_{z\in\gamma}\rad z\). Diameters and distances below use the same norm. Write \([a,b]\) for the square annulus \(a\le\rad z\le b\) when specifying circuits. A dual edge is open exactly when its primal edge is closed. At each bond midpoint round the two medial turns into disjoint arcs on opposite sides of the open bond of either color. The interfaces are Jordan curves. Each bank follows one connected cluster within a bounded number of lattice steps. Equivalently the tiles thicken the two graphs by joining the two sectors of the open color. For free conditions close all exterior primal edges, giving a dual exterior \cite[Section~1.2]{ADHLM}.

Choose an integer \(K\) so large that \cite[Proposition~2.9]{DM} bounds the probability of every event in \(\Lambda_{3m}\) under \(\phi_{Km}^\xi\) by twice its free probability, uniformly in \(\xi\). One can use comparison radius \(\lfloor Km/2\rfloor\). Fix \(u\in(1,1.1)\) such that almost surely no loop of nested \(\CLE_4\) in \(KS\) has \(\ell=u\). Almost every \(u\) works by countability and Fubini. Put
\[
 r=\lfloor um\rfloor,\quad a=\lfloor r/2\rfloor,\quad
 w=\lfloor\delta m\rfloor,\quad E=E_r.
\]
For small fixed \(\delta>0\) let \(E^+\) require an open primal circuit around \(0\) in \([r+w,2r]\). For large \(m\), \(E^+\subset E\). A circuit around \(0\) with \(\ell>r+2\) and \(h\le2r\) suffices for \(E\), irrespective of the convention on the inner layer.

\begin{lemma}\label{lem:collar}
The cost of requiring the inner margin satisfies
\begin{equation}\label{eq:collar}
 \lim_{\delta\downarrow0}\limsup_{m\to\infty}
 \sup_\xi\phi_{Km}^\xi(E\setminus E^+)=0.
\end{equation}
\end{lemma}

\begin{proof}
Both events use only \(\Lambda_{3m}\), so it suffices to consider the free law. On \(E\setminus E^+\) let a dual path from infinity cross any primal edge outside the graph induced by \([r+w,2r]\), and only closed edges in that graph. It can reach a face incident to \(0\). Otherwise the dual component of this face is finite and its boundary consists of open primal edges in the graph. Splitting that even edge set into cycles gives odd total winding modulo two about the face center, hence also about \(0\). This gives \(E^+\).

Stop the path at its first visit below radius \(r+w+2\). Keep the part from its last entrance below \(2r-1\) before this stop. These dual edges are genuinely open. The path up to the stop cannot have crossed an \(E\)-witness, since every edge of that witness it could have crossed belongs to the induced graph. Thus the full dual cluster of the retained path lies outside the witness. Its thickened region has minimum radius in
\([r-O(1),r+w+O(1)]\) and reaches \(2r-O(1)\).

A nearest point of this region to \(0\) lies on the boundary curve facing \(0\), as the radial segment up to first contact shows. If the complementary component of \(0\) is bounded, the curve surrounds the centered square up to radius \(r-O(1)\). This includes the exterior dual cluster. Otherwise it encloses the bounded dual region, whose radial spread is at least \(r-w-O(1)\). Either way we obtain an interface of diameter at least \(m/2\) for large \(m\) with minimum radius in the indicated interval.

Scale by \(m^{-1}\). The discrete-to-continuum part of the loop input bounds the limsup of the free probability by the probability of a loop in \(KS\) with diameter at least \(1/3\) and minimum in \([u-\delta,u+2\delta]\). Indeed the comparison error can be taken smaller than \(\min(\delta/2,1/12)\). The candidate loops meet a fixed compact subset and are almost surely finite in number by local finiteness. The choice of \(u\) proves \eqref{eq:collar}.
\end{proof}

Let \(A\) be the event that in \([a,2r]\) there is an open primal circuit enclosing an open dual circuit, both around \(0\). We take circuits to be simple.

\begin{proposition}\label{prop:response}
For all sufficiently large \(m\) and \(4Km<N\),
\[
 \phi_N^1(A)-\phi_N^0(A)\ge c_* D(m,N)
\]
with \(c_*>0\) independent of \(m,N\).
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:cut} at \(s=Km\). Given both exteriors, complete the samples with their respective conditional FK laws, monotonically and identically when the partitions agree. Write \(\omega^-\le\omega^+\) for the resulting pair. By \eqref{eq:dm} the cut partitions differ with probability at most \(C_KD(m,N)\). Since \(8r<N\), the second part of Lemma~\ref{lem:cut} and monotonicity of \(E\) give
\[
 \PP(\omega^+\in E,\ \omega^-\notin E)
 =\phi_N^1(E)-\phi_N^0(E)\ge c_0D(m,N).
\]
This event requires different cut partitions. Conditioning on both exteriors, the loss on imposing \(E^+\) in the upper sample is therefore at most
\[
 C_K D(m,N)\sup_\xi\phi_{Km}^\xi(E\setminus E^+).
\]
Choose \(\delta\) once by Lemma~\ref{lem:collar}, then \(m\) large, to obtain
\begin{equation}\label{eq:gain}
 \PP(\omega^+\in E^+,\ \omega^-\notin E)\ge (c_0/2)D(m,N).
\end{equation}
An additive error tending to zero without the factor \(D(m,N)\) would not suffice.

Let \(\Gamma\) be the outermost open primal circuit around \(0\) in \([a,2r]\), ignoring the dual requirement, or \(\varnothing\) in its absence. We use the outermost-circuit argument of \cite[(2.5)--(2.6)]{LWZ} and \cite[Lemma~2.2]{Mix}. Two such cycles with at least two common vertices have a 2-connected union, since deletion of any one vertex leaves connected pieces with a common vertex. The unbounded face has a simple boundary enclosing both. With at most one contact their interiors are nested by the Jordan curve theorem. Iterating gives the outermost circuit and shows it can only grow when edges open. A competitor protruding beyond a given open circuit would yield a larger envelope using only edges on or outside it. Hence the outermost choice leaves the strict interior unexplored.

For a deterministic circuit \(L\) let \(T_L\) require a dual-open circuit strictly inside \(L\), around \(0\), with \(\ell\ge a\). Write \(g(L)\) for its probability under the wired interior law with \(L\) open. Set \(T_\varnothing=\varnothing\) and \(g(\varnothing)=0\). By the spatial Markov property,
\[
 \phi_N^i(A)=\E_N^i g(\Gamma),\qquad i=0,1 .
\]
If \(L'\) encloses \(L\), allowing contacts, \(T_L\subset T_{L'}\). The test \(T_L\) uses no edge of \(L\) and is decreasing in the primal states. The wired law inside \(L'\) induces at most wired conditions inside \(L\). Thus, denoting that larger law by \(\PP_{L'}\),
\begin{equation}\label{eq:strict}
 g(L')-g(L)\ge \PP_{L'}(T_{L'}\setminus T_L)\ge0 .
\end{equation}

On the event in \eqref{eq:gain}, \(L'=\Gamma(\omega^+)\) has \(\ell(L')\ge r+w\) and \(L=\Gamma(\omega^-)\) is absent or has \(\ell(L)\le r+2\). Under \(\PP_{L'}\) require two circuits around \(0\) as follows.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item A dual-open circuit lies between radii \(r+2w/3\) and \(r+3w/4\).
\item An open primal circuit lies between \(r+w/4\) and \(r+w/3\), joined by an open path to \(\Lambda_{\lfloor a/2\rfloor}\) inside \(\Lambda_{\lfloor r+w/2\rfloor}\).
\end{itemize}
The first gives \(T_{L'}\). If \(L\) exists, the primal circuit surrounds a point of \(L\) for \(w>8\), so it cannot lie wholly inside \(L\). The connected primal set runs from inside \(L\) to a first hit of \(L\), tangency included. Any witness for \(T_L\) would separate its starting square from \(L\) and cross this open path. Hence \(T_L\) fails.

These requirements have joint probability at least \(c_1>0\). For either circuit take the four rotations of \([-b',b']\times[a',b']\), choosing \(a'<b'\) inside the specified band with margins \(w/100\) and width comparable to \(w\). Long crossings meet transversely in the corner overlaps. Add a horizontal crossing of \([0,r+5w/12]\times[-w/100,w/100]\) for the primal connection. It starts in the smaller square and ends beyond the primal band. Rounding fits inside the margins for large \(m\). All aspect ratios are bounded for fixed \(\delta\). The crossing bounds of \cite[Theorem~2.1]{DM} hold with room for collars under conditioning outside each buffered region, using transverse primal crossings for the dual bounds. Apply positive association within each color. The primal region fits below \(r+w/2\), disjoint from the buffered dual band, so successive conditioning gives the joint bound. Taking expectations in \eqref{eq:strict} and using \eqref{eq:gain} proves the proposition with \(c_*=c_0c_1/2\).
\end{proof}

\subsection{Reading the parity of an enclosing loop}\label{sec:parity}

Fix \(0<t<1/(4K)\), take \(m=\lfloor tN\rfloor\), and set
\[
 s=ut/2,\qquad T=2ut,\qquad Q=\{z:s<\rad z<T\}.
\]
Write \(\PP_\kappa\) for the law of nested \(\CLE_\kappa\) in \(S\) and let \(L_1,L_2,\ldots\) be the successive loops enclosing \(0\), outermost first. Enclosure means nonzero winding, including for nonsimple loops \cite[p.~6 and Section~3.1]{LWZ}. Call a loop eligible if it lies wholly in \(Q\). Let \(P_\kappa^o,P_\kappa^e\) be the probabilities that at least one eligible enclosure has odd, respectively even, index. We index before testing eligibility. The two events may overlap.

Call \(t\) admissible if at \(\kappa=4\) almost surely no \(\ell(L_j)\) equals \(s\) and no \(h(L_j)\) equals \(T\). The excluded values form a countable set.

\begin{proposition}\label{prop:parity}
At each admissible \(t\),
\[
 \lim_{N\to\infty}\phi_N^1(A)=P_4^o,\qquad
 \lim_{N\to\infty}\phi_N^0(A)=P_4^e .
\]
\end{proposition}

\begin{proof}
Use mesh \(\rho=1/N\), so \(a/N=s+O(\rho)\), \(2r/N=T+O(\rho)\). The event \(A\) lies between two tests for a medial loop around \(0\) with dual inner bank, one in \(Q\) contracted and one in \(Q\) expanded by a fixed multiple of \(\rho\) at both rims. Indeed each bank walk follows the loop within \(O(\rho)\), with pauses, so in the contracted annulus it has the same nonzero winding up to orientation. Splitting it into simple cycles gives a winding cycle on each side, the primal one enclosing the dual one. Conversely the dual cluster of a witnessing dual circuit is confined by the primal circuit. Its outer contour surrounds the dual circuit and lies between the circuits up to the tile error. This is the comparison of \cite[Lemma~2.1]{Mix}.

For free conditions the exterior is dual. The first enclosing loop has primal inner bank and the inner colors alternate, since consecutive enclosing contours border the same connected region of one color between them, possibly with holes. Thus the requested depth is even. Under wired conditions the perimeter bonds are independent Bernoulli variables, independent of the remaining bonds. For the interior test set them all open. This gives exactly the free law conditioned on an open perimeter, by the component count. Under planar duality \(p^*/(1-p^*)=4(1-p)/p=2\). The edges to the exterior face are now closed, leaving free FK on the \(2N\) by \(2N\) array of internal face centers with no corner identifications. In this grid the requested inner bank is primal, hence the depth is odd.

Both grids satisfy the boundary requirement of the loop input. The outer medial contour of the all-open rectangle follows the four sides within \(O(\rho)\), including the corner turns, with a uniformly converging parametrization. Translating the shifted grid changes the target and the test by \(O(\rho)\). In the common interior all tested tiles agree after exchanging the colors.

\paragraph{Possible repetitions.}
The loop input alone would allow two nearby discrete enclosures to match one limit loop and change the parity. We give the finite-square version of the marked-point argument of \cite[Proposition~4.3, Steps~1--2]{Orbit}. In either free grid, fix a deterministic index \(j\). When present, condition on the \(j\)-th enclosing loop \(\lambda\), its visited tile states and the exterior. Mark a point \(x\) of \(\lambda\) deterministically from the curve. For \(v\ge\rho\) and \(b>0\) the conditional probability of a next enclosing loop of diameter at least \(b\) within \(v\) of \(x\) is at most
\begin{equation}\label{eq:repeat}
 C\big((v+\rho)/b\big)^\beta
\end{equation}
for some \(\beta>0\), uniformly in the parent.

Indeed, work in the child's inner color, opposite the parent's inner color. If this is dual use the planar dual with its single exterior face, which cannot be enclosed. At a visited tile any open segment of the chosen color lies on the exterior side of \(\lambda\) with both endpoints outside, even if the parent visits both arcs. A bond of that color joining inside to outside must cross the contour and is closed. Thus the component count factors off a free FK law on the strictly interior unvisited subgraph in that color. For each prescribed \(\lambda\) its tiles force it, and its rank is decided by exterior and possibly shared fixed tiles. No further interior condition is imposed.

The child's inner bank follows it by repeated vertices or open edges. Those edges are interior and cannot be open at a tile of \(\lambda\). The bank gives an arm from within \(v+O(\rho)\) of \(x\) to distance at least \(b/2-O(\rho)\). Free FK on this subgraph is dominated on its edges by free FK in a much larger square of the same color, by boundary comparison. This also handles parents at the wall. In the larger square place disjoint buffered annuli of radii \(R,2R\) about the nearest site to \(x\), for
\(R=4^k C_0(v+\rho)\le b/8\), \(k\ge0\), with \(C_0\) large. In each, the four-strip argument of Section~\ref{sec:collar} gives a blocking circuit with conditional probability at least \(c>0\) given the edges off the annulus. Successive conditioning bounds the chance of missing all of them by \((1-c)\) to their number, proving \eqref{eq:repeat}.

\paragraph{Matching the initial segment.}
All enclosures with \(\ell>s\) form an initial segment and have diameter at least \(2s\). Couple the collections with comparison error at most \(\eta\) above a diameter cutoff below \(s/2\), apart from a probability tending to zero for fixed \(\eta>0\). At distance bounded away from \(0\), straight-line homotopy between close parametrizations preserves winding up to sign. This includes the \(O(\rho)\) motion of the target.

For small errors any partner of a tested enclosure therefore encloses the target and has minimum at least \(s/2\). The limiting list down to \(s/2\) is almost surely finite. Its minima strictly decrease, since each inner Jordan curve and its centered closed inscribed square lie strictly inside its predecessor. Both extrema are Lipschitz in Hausdorff distance. Below the random positive gaps between distinct minima and at the two thresholds, the two directions of comparison give an ordered surjection of the discrete initial segment onto the limiting one, preserving the test \(h<T\). This applies also to the contracted and expanded tests. Only consecutive repetitions can affect the depth.

If the limiting segment has length at most \(J\), the first repeated pair has parent index \(j\le J\). Its child has diameter at least \(s\) for large \(N\), and comes within \(2\eta\) of the marked parent point by the common partner. Sum \eqref{eq:repeat} with \(v=2\eta+\rho\), \(b=s\) over deterministic indices \(j\le J\) under the original lattice marginal, without conditioning on successful matching. After \(N\to\infty\) the error is bounded by
\[
 \PP_4(\#\{j:\ell(L_j)>s\}>J)+CJ(2\eta/s)^\beta+o_{\eta\downarrow0}(1),
\]
where the last term accounts for the random gaps. Let \(\eta\downarrow0\) and then \(J\to\infty\). This proves both limits.
\end{proof}

\subsection{From counting intensities to the upper bound}\label{sec:density}

Take \(4<\kappa\le9/2\). Let \(m_\kappa^o,m_\kappa^e\) be the expected counting measures of the odd and even enclosing loops that miss \(\partial S\), keeping the original index even when an ancestor touches the boundary. We use the formula for full loops in \cite[Definition~1.4, Theorem~1.5 and Sections~3.1--3.2]{LWZ}, with the supplementary arguments in \cite[Appendix~B]{Electric}. We need uniform constants as \(\kappa\downarrow4\).

For an eligible loop \(\gamma\) let \(x\) be the parameter of the ring between its filled hull and \(\partial S\), of modulus \((2\pi)^{-1}\log(1/x)\). The Euclidean disk of radius \(s\) lies in the component of \(0\) and the hull lies in the disk of radius \(\sqrt2 T\). The ring contains the round annulus with radii \(\sqrt2 T,1\) and lies in the one with radii \(s,\sqrt2\), for small \(t\). Both inclusions are essential, by winding about \(0\). Monotonicity of modulus gives
\[
 s/\sqrt2\le x\le\sqrt2 T.
\]
Set \(v=\kappa/4-1\in(0,1/8]\) and \(\alpha=3\kappa/8-1=1/2+3v/2\). Dividing the two sums in \cite[(1.5)]{LWZ} by \(-\sin(\pi v)\) gives
\[
 \frac{\dd m_\kappa^o}{\dd m_\kappa^e}(\gamma)
 =\frac{\sum_{k\in\Z} a_k}{\sum_{k\in\Z}(-1)^k a_k},
 \qquad
 a_k=\frac{\sin((k+1)\pi v)}{\sin(\pi v)}
 x^{k^2/2+vk(k+2)/2}.
\]
Here \(a_{-1}=0\), \(a_0=1\), \(a_1=2\cos(\pi v)x^\alpha\). For \(|k|\ge2\) the exponent is at least \(k^2/2\) and the sine quotient is bounded in absolute value by \(|k+1|\). Thus both tails are \(O(x^2)\) uniformly for \(x\le1/2\), by summing \((|k|+1)2^{2-k^2/2}\). The normalized denominator stays above \(1/2\) for small \(x\). Since \(\cos(\pi v)\ge\cos(\pi/8)\) and \(\alpha\le11/16\), on eligible loops
\begin{equation}\label{eq:ratio}
 1+ct^\alpha\le\frac{\dd m_\kappa^o}{\dd m_\kappa^e}\le1+Ct^\alpha
\end{equation}
for all sufficiently small \(t\), uniformly in \(\kappa\).

\paragraph{The deepest eligible loop of each parity.}
An eligible enclosure has target component of conformal radius at least \(s\). Along the chain these radii tend to zero by successive independent identically distributed positive logarithmic losses \cite[Proposition~1 and Theorem~1]{SSW}. Thus only finitely many loops qualify. To turn counting into existence, let \(H_\kappa(\gamma)\) be the probability that in a fresh nested ensemble in the component of \(0\) inside \(\gamma\), none of the enclosures at relative depths \(2,4,\ldots\) lies in \(Q\). The test stays in the original coordinates.

At each deterministic \(j\) the recursive nesting law, given \(L_j\) and its ancestors, gives this probability for the absence of a later eligible loop of the same parity. It is the same measurable function for both parities. For instance, mix the indices independently with strictly positive summable probability weights and take the conditional probability given the resulting trace. The component is determined measurably by the trace, since connections from \(0\) to rational points can be tested by rational polygonal paths avoiding it and the square boundary. The nesting law therefore gives the same version at each index.

Pathwise each nonempty parity class of eligible loops has exactly one deepest member. Summing the conditional expectations at deterministic indices and using Tonelli gives
\[
 P_\kappa^i=\int \ind_{\{\gamma\subset Q\}}H_\kappa(\gamma)\,
                          m_\kappa^i(\dd\gamma),\qquad i=o,e.
\]
This keeps the selection probability inside the integral. Applying \eqref{eq:ratio} to the common nonnegative weight yields
\begin{equation}\label{eq:diff}
 P_\kappa^o-P_\kappa^e\le Ct^\alpha P_\kappa^e\le Ct^\alpha .
\end{equation}

\begin{proof}[Proof of \eqref{eq:upper}]
Fix an admissible \(t\). By Aru, Holden, Powell and Sun \cite[Section~2.1.6 and Proposition~3.12]{AHPS}, the first \(J\) enclosing traces about \(0\) in the disk converge jointly in Hausdorff law as \(\kappa\downarrow4\) to the corresponding \(\CLE_4\) traces. A fixed conformal map to \(S\) fixing \(0\) extends homeomorphically to the closures, so this holds in \(S\) too. The enclosures are already indexed. Only the extrema \(\ell,h\) have to pass through Hausdorff convergence, and admissibility gives continuity of the finite tests almost surely.

A witness after \(J\) forces \(h(L_J)\ge s\). Indeed the closure of the target component lies in the convex hull of the enclosing trace, since the winding vanishes outside that hull. This also holds for touching loops. The closed-set bound gives
\[
 \limsup_{\kappa\downarrow4}\PP_\kappa(\exists j>J:\ L_j\subset Q)
 \le \PP_4(h(L_J)\ge s).
\]
The right side tends to zero as \(J\to\infty\) by local finiteness, since the limiting loops lie in the compact hull of the first simple loop and \(h\ge s\) forces diameter at least \(s\). Taking \(\kappa\downarrow4\) and then removing the truncation gives \(P_\kappa^i\to P_4^i\). Thus \eqref{eq:diff} passes to four without evaluating the density there.

Separately take \(N\to\infty\) at the same \(t\) in Propositions~\ref{prop:response} and~\ref{prop:parity}. We obtain
\[
 c_*\limsup_{N\to\infty}D(\lfloor tN\rfloor,N)
 \le P_4^o-P_4^e\le C\sqrt t .
\]
For any excluded \(t\) choose admissible \(t'\in(t/2,t)\). Eventually \(m'=\lfloor t'N\rfloor\) satisfies \(m/3\le m'<m\). By \eqref{eq:dm},
\[
 \frac{D(m,N)}{D(m',N)}\asymp\frac{d(m')}{d(m)}
 \asymp\frac{1}{D(m',m)}\le C .
\]
This proves \eqref{eq:upper} for every sufficiently small fixed \(t\).
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}